\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\definecolor{ocean}{RGB}{0,90,96}
\definecolor{ochre}{RGB}{161,63,9}
\usepackage[colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean]{hyperref}
\hypersetup{pdftitle={The complexity of one-dimensional Gromov-Wasserstein transport},pdfauthor={Tom He},pdfsubject={Optimal transport and computational complexity}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\shead}[1]{\subsubsection*{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\TT}{\mathcal T}
\newcommand{\bfu}[1]{\textcolor{ocean}{\mathbf{#1}}}
\newcommand{\CC}{\mathbb C}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\GG}{\mathcal G}
\title{\vspace{-1.7em}\LARGE\bfseries The complexity of one-dimensional\\[2pt] Gromov--Wasserstein transport}
\author{Tom He\thanks{ChatGPT generated most of the manuscript and the proposed proofs. The author understands parts of the argument. The complete proofs have not been independently verified by a human.}}
\date{\small December 21, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the unregularized Gromov--Wasserstein problem on the line with squared distances and quadratic loss. For two lists of rational locations and probabilities, we give a deterministic algorithm that computes the exact squared distance and an optimal coupling in polynomial bit time. For support sizes $m,n$, the algorithm makes $O((mn)^6)$ calls to linear transportation problems. We prove this bound by counting the edges of a two-dimensional projection of the transportation polytope. For absolutely continuous laws, we give two limits on explicit formulas. With four elementary quantile pieces per marginal, we construct a family on which no generalized quadrature represents the squared distance on any nonempty open subinterval of the parameter domain. For piecewise uniform laws, no fixed number of adaptive integrals of bounded-degree polynomials in quantile values determines the distance, even with arbitrary postprocessing. Both obstructions also apply to a specified probability under an optimal coupling.
\end{abstract}

\section{Introduction}\label{sec:intro}
On the real line, ordinary quadratic transport pairs equal ranks. If $F_\mu$ is the distribution function of a probability law $\mu$ and $Q_\mu(u)=\inf\{x:F_\mu(x)\ge u\}$ for $0<u<1$, the squared Wasserstein distance is
\begin{equation}
 W_2^2(\mu,\nu)=\int_0^1\big(Q_\mu(u)-Q_\nu(u)\big)^2\dd u .
 \label{eq:w}
\end{equation}
The order on the line serves two purposes in \eqref{eq:w}. It gives an exact algorithm for weighted samples and a formula for arbitrary laws with finite second moments. We ask how much of each conclusion survives when the cost compares distances within the two samples.

Let $\mathcal P_4(\R)$ be the probability laws on $\R$ with finite fourth moment. For $\mu,\nu\in\mathcal P_4(\R)$ let $\Pi(\mu,\nu)$ be their joint laws and take $(X,Y),(X',Y')$ independently with common law $\pi\in\Pi(\mu,\nu)$. Our convention for the $(2,2)$-Gromov--Wasserstein distance $D=D(\mu,\nu)$ is the nonnegative square root of
\begin{equation}
 D^2(\mu,\nu)=\min_{\pi\in\Pi(\mu,\nu)}
 \E_{\pi\otimes\pi}\!\left[\big((X-X')^2-(Y-Y')^2\big)^2\right].
 \label{eq:gw}
\end{equation}
The minimum exists. The set of couplings is weakly compact by tightness of the fixed marginals and closedness of the marginal constraints. Weak convergence of the product laws and nonnegativity of the continuous integrand give lower semicontinuity. The fourth moment assumption makes the cost finite.

Zhang, Goldfeld, Mroueh and Sriperumbudur \cite[Section 4.2, p.~1629]{zhang} ask whether the one-dimensional problem has a simple solution. The direct analogue of sorting would compare equal ranks and opposite ranks, since reversing one sample preserves all its internal distances. Beinert, Heiss and Steidl \cite[pp.~2--4 of the preprint]{bhs} give examples in which both choices fail, even for uniform samples of the same size. See also the authors' correction to Theorem~3.1 of Vayer et al.\ \cite{vayer}. The failure of the two sorted assignments leaves open both the cost of exact computation and the possibility of other formulas.

Two related results help distinguish these issues. Ryner, Kronqvist and Karlsson \cite[Algorithm 1]{ryner} use a low-dimensional projection in global optimization for Euclidean point clouds. In one dimension we bound the number of relevant vertices of the projection for all positive marginals. This count controls the running time even when a coupling splits an atom among several targets. For compactly supported laws with an absolutely continuous source, Dumont, Lacombe and Vialard \cite[Theorem 3.6]{dlv} prove existence of an optimal plan supported on at most two graphs. Our one-parameter examples for generalized quadratures have a unique optimal map on the parameter intervals of interest. The difficulty is to compute where that map changes its assignment.

We give a polynomial bit algorithm for finite rational inputs and consider two precise interpretations of a formula for general laws. The two interpretations are ours. The first specifies the operations used to express a function of a scalar parameter. The second specifies how much information a procedure can obtain from the quantiles. In each case we study the optimal value itself.

\section{Main results}\label{sec:main}
\subsection{Exact computation with arbitrary rational weights}
The input consists of two explicit lists defining
\[
 \mu=\sum_{i=1}^m r_i\delta_{x_i},\qquad
 \nu=\sum_{j=1}^n s_j\delta_{y_j}.
\]
Each location and each nonnegative probability is encoded as a signed binary numerator and a positive binary denominator. The probabilities in each list sum to one. Write $L$ for the total input length, including the list sizes, and $N=mn$. A linear transportation call optimizes a linear functional over nonnegative tables with the given margins and returns an optimizing table.
\begin{thm}[Exact computation]\label{thm:main}
A deterministic algorithm returns a rational optimal coupling on the original labels and the exact rational value $D^2$ in time polynomial in $L$. It uses $O(N^6)$ linear transportation calls, with an upper bound independent of all denominators. For a rational threshold $t$, the decision problem $D^2\le t$ belongs to $\mathsf P$.
\end{thm}
Two weights $2^{-b}$ and $1-2^{-b}$ illustrate the role of the encoding. They use $O(b)$ bits, whereas an equal-weight list representing masses at two distinct locations needs at least $2^b$ entries. Section~\ref{sec:count} counts the possible changes of a linear optimizer using the original cumulative masses. Section~\ref{sec:algo} implements the search and proves the bit bound.

\subsection{Expressions in a scalar parameter}\label{sec:models}
We use the class $\GG$ of generalized quadratures with the enlarged list of basic functions in Khovanskii \cite[Sections 6--11]{kh}. A formula represents a real function locally if its complex analytic germ restricts to that function near the point in question. Start with constants, the basic elementary functions, and all single-valued $S$-functions, that is, single-valued analytic functions with at most countably many singular points in the sense of \cite{kh}. Allow finitely many compositions, globally meromorphic functions on $\CC^j$ applied to $j$ previously obtained functions, differentiation, one-variable primitives, and analytic branches solving monic polynomial equations of arbitrary finite degree over previously obtained functions. The subclass in which every solve has degree at most $k$ will be called $k$-quadratures.

A primitive of $f$ satisfies $G'=f$. A definite integral with an arbitrary parameter-dependent integrand would enlarge the class. We illustrate the effect of allowing such an integral in Section~\ref{sec:limits}. Finite case distinctions by analytic comparisons cause no problem for a local lower bound. On a smaller open interval each nonidentically zero test has constant sign, and an identically zero test has a fixed outcome.

For a coupling $\pi$ define the centered joint probability
\begin{equation}
 H(\pi)=\pi\{X-\E X\le0,\ Y-\E Y\le3/2\}.
 \label{eq:prob}
\end{equation}
We consider each output separately. In particular, the difficulty of describing an optimizing coupling need not imply any difficulty in evaluating its cost.
\begin{thm}[Generalized quadratures]\label{thm:class}
There is a one-parameter family of pairs of compactly supported, absolutely continuous laws on a nonempty open interval of parameters for which the optimizer $\pi_*$ is unique. Each marginal quantile has four pieces, each affine or exponential up to affine changes of coordinates. The distribution functions are elementary. None of $D^2$, $D$ and $H(\pi_*)$ belongs to $\GG$ on any nonempty open subinterval.
\end{thm}
Section~\ref{sec:binary} first shows how a fixed binary target encodes the maximum of an arbitrary $C^2$ function on an interval. Sections~\ref{sec:blocks} and \ref{sec:analytic} construct two densities and recover the optimizing cut from the derivative of the value. This recovery step lets us use a property of the inverse function to rule out a formula for the distance.

\subsection{Adaptive observations of the marginal quantiles}\label{sec:query}
Fix nonnegative integers $K,d$. A deterministic procedure observes at most $K$ real numbers. Each observation is a finite sum of terms of the form
\begin{equation}
 \int_\Omega P_\omega\!\left(Q_{\tau_1}(u_1(\omega)),\ldots,
                 Q_{\tau_j}(u_j(\omega))\right)\dd\sigma(\omega),
 \qquad \tau_i\in\{\mu,\nu\}.
 \label{eq:query}
\end{equation}
Here $j$ is any finite integer, $\sigma$ is a measure, the ranks $u_i$ are measurable with values in $[0,1]$, and the polynomials $P_\omega$ have total degree at most $d$ and integrable coefficients. We use bounded inputs and one-sided limits at the endpoints. This includes point evaluations and permits the use of many ranks in one scalar observation.

The measure, ranks, marginals sampled, number of arguments and coefficients are chosen solely from previous scalar answers and public information about the family, including the fixed rank partitions. Between observations and at output any function of the answers is allowed. The only access to the unknown input is through \eqref{eq:query}. In particular, \eqref{eq:w} uses one observation of degree two.
\begin{thm}[Quantile observations]\label{momentlower}
For each $n\ge2$ there is a family of piecewise uniform laws with $6n+2$ source intervals and a fixed target on four intervals. Put $a=\max\{2,d\}$. If
\begin{equation}
 n>1+K a(a+1)^{2K},\label{eq:n}
\end{equation}
no such procedure can determine $D^2$ on the entire family. The same conclusion holds separately for $D$ and for returning $H(\pi_*)$ for any optimal plan $\pi_*$. The target may depend on $n$.
\end{thm}
For fixed $d$ this requires $\Omega_d(\log n)$ observations in the worst case, by taking logarithms in the reverse inequality to \eqref{eq:n}. For nonadaptive observations, even real analytic functions of the local parameters require at least $n-1$ scalar answers to recover the value. We prove these statements in Section~\ref{sec:adaptive}.

\section{Reduction to two mixed moments}\label{sec:red}
Translation of either marginal preserves \eqref{eq:gw}. Henceforth $X$ and $Y$ are centered unless specified otherwise. Write $a_j=\E X^j$, $b_j=\E Y^j$ for $j=2,4$, and put
\[
 A_\pi=\E_\pi[X^2Y^2],\qquad B_\pi=\E_\pi[XY],\qquad J_\pi=A_\pi+2B_\pi^2 .
\]
Independence of the copies and centering give
\begin{align*}
 \E(X-X')^4&=2a_4+6a_2^2,\qquad \E(Y-Y')^4=2b_4+6b_2^2,\\
 \E[(X-X')^2(Y-Y')^2]
 &=\E[(X^2+X'^2)(Y^2+Y'^2)]+4\E[XY]\E[X'Y']\\
 &=2A_\pi+2a_2 b_2+4B_\pi^2 .
\end{align*}
Each omitted cross term contains a centered factor independent of the other factors. Expanding the square in \eqref{eq:gw} now gives
\begin{equation}
 D^2=K_0-4\max_{\pi\in\Pi(\mu,\nu)}J_\pi,\qquad
 K_0=2a_4+2b_4+6a_2^2+6b_2^2-4a_2 b_2 .
 \label{red}
\end{equation}
The two moments also give a necessary support condition. For any competitor $\rho$,
\begin{equation}
 J_\rho-J_\pi=\int (x^2y^2+4B_\pi xy)\dd(\rho-\pi)
                +2(B_\rho-B_\pi)^2 . \label{eq:linearize}
\end{equation}
If $\pi$ maximizes $J$, the integral must be nonpositive. It follows that any two pairs in its support satisfy
\begin{equation}
 (x-x')(y-y')\big[(x+x')(y+y')+4B_\pi\big]\ge0 .
 \label{swap}
\end{equation}
Indeed the left side is the difference in linear rewards before and after exchanging the two targets. A strict violation persists on two disjoint neighborhoods. Take equal positive submasses there, draw independently from their normalized laws and exchange the targets. Reinserting the two new submasses keeps both marginals and improves the linear reward, contradicting \eqref{eq:linearize}.

In the finite case we bound the number of changes of a linear optimum as the coefficient of $xy$ varies. In the continuous examples we use \eqref{swap} to reduce every optimal plan to a single cut, then compare the nonlinear scores of all feasible cuts.

\section{A polynomial bound on the number of upper edges}\label{sec:count}
\subsection{The moment polygon}
Delete zero masses, merge equal locations on each side, and sort strictly. An aggregate entry may be split among coincident original labels by their conditional proportions on each side. This preserves the objective and all marginals. The new sizes, again called $m,n$, do not exceed the original ones. Translate each marginal by its own mean. All coordinates below are centered for \eqref{eq:gw}, although the polygon bound will hold without centering.

Write $\TT$ for the nonnegative $m\times n$ tables $P$ with row sums $r$ and column sums $s$. For $P\in\TT$ put
\[
 B(P)=\sum_{ij}P_{ij}x_i y_j,\qquad
 A(P)=\sum_{ij}P_{ij}x_i^2y_j^2,\qquad J(P)=A(P)+2B(P)^2.
\]
Define $\mathcal P=\{(B(P),A(P)):P\in\TT\}$. This is a compact convex polygon, possibly a segment or a point. Its upper chain consists of the largest ordinate $A$ at each abscissa $B$. Count only vertices, omitting collinear interior points. The endpoints come from opposite and common quantile matching, since these minimize and maximize $B$. To see uniqueness of these two tables, a strict inversion can be improved for the maximum by uncrossing two positive submasses. Without inversions the joint CDF is the minimum of the two marginal CDFs. Reflect one side for the minimum. If either side is constant, the coupling is unique.

Since $A+2B^2$ increases with $A$ and is convex on every upper edge, its maximum is attained at an upper vertex. Each nonvertical upper edge has a distinct parameter $\lambda$ exposing it by
\begin{equation}
 \max_{P\in\TT}\sum_{ij} c_\lambda(x_i,y_j)P_{ij},\qquad
 c_\lambda(x,y)=x^2 y^2+\lambda xy .
 \label{eq:linear}
\end{equation}
The parameter equals minus the slope of the edge. Here $\lambda$ ranges over all real numbers, including values that need not equal $4B(P)$ at either endpoint. We count these parameters, with no genericity assumption on locations or probabilities.

\begin{thm}[Upper chain bound]\label{thm:shadow}
For arbitrary strictly ordered real locations and positive real marginals, let $H$ be the number of upper vertices of $\mathcal P$. Then
\begin{equation}
 H\le 2+\binom m2\binom n2+
 4\left(N^3+2N^4+2N^6\right).
 \label{eq:bound}
\end{equation}
\end{thm}
The proof has two parts. Each edge supplies an alternating cycle, whose shape follows from the two-point exchange inequalities. Along most of the cycle the row and column totals then determine the order of its steps up to a single relative shift. This second step lets us count the cycles even though the positive entries of their tables can be arbitrarily small.

An earlier unpublished argument for equally weighted samples of equal size motivated the study of this projection. The proof below is self-contained. The main additional issue with unequal weights is that the turning points of a cycle need not be consecutive in either list.
\subsection{One alternating cycle witnesses each upper edge}
Fix an upper edge with parameter $\lambda$. Its inverse image is the exposed optimal face $F$ of \eqref{eq:linear}. The functional $B$ varies on $F$. We will need a single edge of $\TT$ within $F$, even when many tables are optimal at once.

\begin{lem}[Cycle witness]\label{lem:witness}
There is an optimal table $P$ whose positive support, viewed as a bipartite graph on rows and columns, contains exactly one simple cycle. Give alternating signs $+1,-1$ to its cells, zero elsewhere, and denote the resulting matrix by $Z$. Then
\[
 B(Z)\ne0,\qquad \lambda=-A(Z)/B(Z).
\]
Here the two moment functionals are extended linearly to signed matrices.
\end{lem}
\begin{proof}
If $\dim F=1$, take that edge. Otherwise choose a vertex $Q$ of $F$ that does not maximize $B$. Some edge of $F$ incident to $Q$ increases $B$. Indeed take a linear functional minimized uniquely at $Q$ on $F$, and slice $F$ just above its minimum, below the value at every other vertex. Each vertex of this slice lies on an edge incident to $Q$, since slicing a face of dimension at least two through its relative interior leaves a nontrivial segment. The segment from $Q$ to a maximizer of $B$ meets the slice at a point with larger $B$, so a vertex of the slice also has larger $B$. This proves the assertion. The selected edge of $F$ is an edge of $\TT$ as well. Take $P$ in its relative interior.

At $P$ the space of two-sided feasible directions consists exactly of matrices with zero margins and support contained in the positive support of $P$. Small multiples of either sign are feasible. This space is one dimensional because $P$ lies inside an edge. Any nonzero direction requires a cycle, by deleting leaves on a forest. Each simple cycle gives an alternating direction, and two distinct simple cycles have different supports and therefore independent directions. There is precisely one cycle. Its alternating direction spans the edge, proving both assertions by constancy of $A+\lambda B$ there.
\end{proof}
A four-cell cycle has only $\binom m2\binom n2$ choices. The parameter $\lambda=0$ accounts for at most one upper edge. For a negative parameter reflect $y$ to $-y$ and reverse the order of its labels. The support is relabeled, $A$ is preserved and $B$ changes sign. For the rest of the proof of Theorem~\ref{thm:shadow}, we assume $\lambda>0$ and a cycle of length $2k$ with $k\ge3$.

\shead{Two restrictions on the support}
Call a cell active if $P_{ij}>0$. Moving equal small masses from two active cells to their swapped partners gives, for any two active cells $(i,j),(a,b)$,
\begin{equation}
 (x_i-x_a)(y_j-y_b)
 \left[\lambda+(x_i+x_a)(y_j+y_b)\right]\ \ge\ 0.
 \label{eq:swap}
\end{equation}
If $(i,j),(i',j)$ are active with $i<u<i'$ and $(u,v)$ is active with $v\ne j$, then
\begin{equation}
                         |y_v|<|y_j|.
 \label{eq:nest}
\end{equation}
Indeed $f(x)=c_\lambda(x,y_v)-c_\lambda(x,y_j)$ satisfies $f(x_u)\ge\max\{f(x_i),f(x_{i'})\}$ by two swaps. If $y_v^2>y_j^2$, strict convexity rules this out. Equality of squares makes $f$ affine with nonzero slope. Interchanging rows and columns gives the transposed rule.

\subsection{The cycle must follow the two sorted orders}
For the cycle alone denote the ordered row indices by $i_1<\cdots<i_k$ and column indices by $j_1<\cdots<j_k$. Write $u_h=x_{i_h}$ and $v_h=y_{j_h}$.

\begin{lem}[Shape of the cycle]\label{lem:shape}
After possibly interchanging the two marginals, $u_1<0<v_k$ and the cycle consists of the closing cell $(i_1,j_k)$ together with the path
\begin{equation}
 W=\big((i_1,j_1),(i_2,j_1),(i_2,j_2),(i_3,j_2),\ldots,
            (i_k,j_{k-1}),(i_k,j_k)\big).
 \label{eq:stair}
\end{equation}
Here every move increases one index and fixes the other. For $1<h<k$, all active columns of row $i_h$ lie in $[j_{h-1},j_h]$. For $1<h<k$, all active rows of column $j_h$ lie in $[i_h,i_{h+1}]$.
\end{lem}
\begin{proof}
For each column join any two of its active rows by a chord, placing the rows on a circle in increasing cyclic order. Chords using distinct columns cannot have strictly interleaving endpoints. Such an interleaving would give both $|y_v|<|y_j|$ and $|y_j|<|y_v|$ by \eqref{eq:nest}. The same noninterleaving property holds for pairs of columns joined through distinct rows.

Project the cycle onto its $k$ rows by joining the two rows used by each cycle column. This is a simple noncrossing cycle. Its edges must join cyclic neighbors. Otherwise a chord with vertices on both open sides would force the rest of the cycle to cross that chord while visiting both sides. The analogous statement holds on the columns.

In particular one column joins rows $i_1,i_k$. Every other cycle column meets an interior cycle row, so \eqref{eq:nest} makes this joining column strictly largest in absolute location among the cycle columns. It is therefore either $j_1$ or $j_k$. Likewise the row joining $j_1,j_k$ is either $i_1$ or $i_k$ and has strictly largest absolute row location. The two joining indices cannot both be the first, or both be the last. In either case the cells $(i_1,j_k),(i_k,j_1)$ would be active and $(u_1+u_k)(v_1+v_k)>0$, contradicting \eqref{eq:swap}. Transposition therefore lets us take the joining row to be $i_1$ and the joining column to be $j_k$. This gives $u_1<0<v_k$. To see the order explicitly, start at $i_1$ and follow the cycle through $j_1$. The next row must be $i_2$, since the other cyclic neighbor $i_k$ is already joined to $i_1$ through $j_k$. Likewise the next column must be $j_2$. In each projection, the rest of the traversal is forced by cyclic adjacency. This gives \eqref{eq:stair}.

Finally, an interior cycle row $i_h$ has two cycle columns $j_{h-1},j_h$. An additional active cycle column in that row would create another cycle. Any other column outside the stated interval lies in a different open cyclic gap between successive cycle columns. Join this extra column to whichever of $j_{h-1},j_h$ is not an endpoint of that gap. The resulting chord crosses the gap chord, which belongs to another row. This is impossible. The argument includes the gap from $j_k$ back to $j_1$. Interchanging rows and columns gives the asserted restriction on each interior cycle column.
\end{proof}

\subsection{At most one exceptional cell on the path}
Call a cell \emph{exceptional} if $\lambda+4x_i y_j<0$ and \emph{regular} otherwise. The equality case belongs to the regular class.

\begin{lem}[One exception]\label{lem:bad}
At most one cell in the path $W$ in \eqref{eq:stair} is exceptional. The closing cell is excluded from this statement.
\end{lem}
\begin{proof}
Two exceptional cells cannot increase strictly in both coordinates. They would lie in the same opposite-sign quadrant, and for such an ordered pair $(x,y),(x',y')$,
\[
 (x+x')(y+y')\le -4\sqrt{|xy|\,|x'y'|}<-\lambda ,
\]
contrary to \eqref{eq:swap}. Thus two exceptional cells in $W$ would have to be consecutive and share a row or column.

For a horizontal pair in row $u_h$ at $v_{h-1},v_h$ with $2\le h\le k$, exceptionality of both gives
$\lambda+2u_h(v_{h-1}+v_h)<0$.
If $u_h<0$, the column sum is positive. Replacing $2u_h$ by $u_{h-1}+u_h$ preserves strict negativity, contradicting the swap test on the two diagonal cells at indices $h-1,h$. If $u_h>0$, the column sum is negative and $h<k$ since $v_k>0$. Replace $2u_h$ by $u_h+u_{h+1}$ and use the active cells $(u_h,v_{h-1}),(u_{h+1},v_h)$.

For a vertical pair in column $v_h$ at $u_h,u_{h+1}$ we have $\lambda+2v_h(u_h+u_{h+1})<0$. If $v_h>0$, replace $2v_h$ by $v_h+v_{h+1}$ and use the diagonal cells at $h,h+1$. If $v_h<0$, both row locations are positive, so $h>1$ since $u_1<0$. Replace $2v_h$ by $v_{h-1}+v_h$ and use $(u_h,v_{h-1}),(u_{h+1},v_h)$. Each comparison contradicts \eqref{eq:swap}. A zero coordinate cannot occur in an exceptional cell.
\end{proof}

\begin{lem}[Filling the gaps]\label{lem:gap}
If $(i,j),(i',j)$ are active regular cells with $i<i'$, every row $a$ strictly between them sends its entire mass to column $j$. The corresponding statement holds for two active regular cells in one row.
\end{lem}
\begin{proof}
Suppose $(a,b)$ is active with $b\ne j$. By \eqref{eq:nest}, $|y_b|<|y_j|$. If $b<j$, then $y_j>0$ and $0<y_b+y_j<2y_j$. The inverted pair $(i,j),(a,b)$ forces
\[
                 4x_i y_j < (x_i+x_a)(y_j+y_b)\le-\lambda .
\]
Indeed the sum $x_i+x_a$ is negative and strictly greater than $2x_i$. This contradicts regularity. If $b>j$, then $y_j<0$ and $2y_j<y_j+y_b<0$. Use $(a,b),(i',j)$ to obtain $4x_{i'}y_j<(x_{i'}+x_a)(y_j+y_b)\le-\lambda$. Transpose for the row version.
\end{proof}

\subsection{Counting paths by shifted cumulative masses}
A run is a nonempty consecutive portion of $W$ consisting of regular cells. Fix the orientation in Lemma~\ref{lem:shape}. We count all possible runs for the given marginals across every positive parameter and every cycle witness.

\begin{lem}[Finite record for a run]\label{lem:merge}
For fixed first and last cells $(a,b),(c,d)$, at most $1+(c-a)(d-b)\le N$ distinct runs are possible.
\end{lem}
\begin{proof}
Expand every jump in a run into unit grid steps. Each inserted cell is positive by Lemma~\ref{lem:gap} and carries the full marginal mass of the index skipped by the jump. Furthermore, \emph{every row strictly between $a,c$ and every column strictly between $b,d$ spends its entire marginal on this expanded run}. Indeed a skipped index is covered by the gap lemma. An internal cycle row has both its cycle cells in the run, since the run starts in an earlier row and ends in a later row. All its active columns lie between those two cells by Lemma~\ref{lem:shape}. The expansion includes all of them. The proof for internal columns is identical. The endpoint rows and columns may spend additional mass elsewhere.

Read the actual positive masses of the expanded run consecutively, accumulating their sum. Each vertical step out of row $i$ occurs at a cumulative mass $R_i+\alpha$, and each horizontal step out of column $j$ at $S_j+\beta$, where
\[
   R_i=\sum_{p\le i}r_p,\qquad S_j=\sum_{q\le j}s_q,\qquad
   a\le i<c,\quad b\le j<d .
\]
For example $\alpha$ is the run's mass in row $a$ minus $R_a$. All interior row totals are fixed, so the same offset works throughout. The column formula is analogous. Empty lists of steps need no offset.

The step order is therefore the merge of the two increasing lists
\[
      (R_i+\theta)_{a\le i<c}\quad\text{and}\quad(S_j)_{b\le j<d},
      \qquad \theta=\alpha-\beta .
\]
There are no ties, since each successive step follows a strictly positive cell. The order can change only at one of $(c-a)(d-b)$ differences $S_j-R_i$. Once the order is fixed the expanded path is fixed. Its endpoints and all its turns give exactly the original run, because successive jumps in $W$ alternate directions. Singletons and straight runs obey the same bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shadow}]
A run has at most $N^2$ endpoint pairs, hence at most $N^3$ possibilities. With no exceptional cell this counts all of $W$. A single exceptional endpoint gives at most $2N^4$ possibilities. An interior exception separates two runs. Its two neighbors in $W$ determine it up to the two other corners of their rectangle, giving at most $2N^6$ possibilities. The index of the exceptional cell is implicit in the lengths of the two recorded runs. The path determines the closing cell and the entire cycle. Thus Lemma~\ref{lem:witness} determines at most one parameter per record. Allow two choices of transposition and two of reflection. Adding the four-cell cycles, the zero parameter and one extra vertex proves \eqref{eq:bound}.
\end{proof}

\section{An exact algorithm and its bit complexity}\label{sec:algo}
\subsection{Computing the upper chain}\label{sec:search}
We use the dichotomic procedure for bicriteria transportation \cite{aneja}. Given two vertices $p=(B_p,A_p)$ and $q=(B_q,A_q)$ with $B_p<B_q$, let $d_B=B_q-B_p$ and $d_A=A_q-A_p$. The subproblem for the chord $pq$ is
\begin{equation}
 \text{maximize }\quad W_{pq}(P)=d_B A(P)-d_A B(P),
 \qquad\text{then minimize }B(P)\text{ among ties}.
 \label{eq:chord}
\end{equation}
The second objective chooses the left endpoint of any exposed segment. Section~\ref{sec:bits} implements both objectives with one integer linear cost.

\medskip
\noindent\textbf{Algorithm 1. Exact weighted transport on the line.}

\smallskip\noindent\emph{Input.} The two lists of Section~\ref{sec:main}. All arithmetic and all comparisons are exact.
\begin{enumerate}
\item Remove zero masses, merge equal locations and sort each list. Subtract its weighted mean from each list and compute $K_0$ in \eqref{red}. If either list now has length one, use the product of the two original marginals, return this coupling and $K_0$, and stop.
\item Match the smallest remaining source with the largest remaining target, sending the smaller remaining mass and removing every exhausted entry. Repeat until no mass remains. Do the same with both lists in increasing order. Store the two moment points $p,q$ in increasing order of $B$ along with their tables. Initialize a stack with $(p,q)$.
\item If the stack is empty, proceed to step 5. Otherwise pop $(p,q)$, solve \eqref{eq:chord} and compute the moment point $h$ of the returned table. Break remaining flow ties by fixed index order in the path algorithm of Section~\ref{sec:flow}.
\item If $d_B(A_h-A_p)-d_A(B_h-B_p)=0$, retain the chord and return to step 3. Otherwise store $h$ and its table, push $(h,q)$ and $(p,h)$, and return to step 3.
\item Among stored vertices choose one with largest $A+2B^2$, taking the smallest $B$ in a tie. Denote its table by $P_*$ and its score by $J_*$. For an aggregate cell of mass $P_{*ij}$ and original labels $a,b$ in its row and column groups, return mass
\[
 P_{*ij}\frac{r_a^{\rm orig}}{r_i}\frac{s_b^{\rm orig}}{s_j}.
\]
Fill all deleted rows and columns with zeros. Return this table and $K_0-4J_*$.
\end{enumerate}

\noindent\emph{Output.} An optimal coupling on the input labels and the squared distance in reduced rational form.

In step 2 each run of the matching routine starts with fresh copies of the two mass lists. The two matching routines exhaust both lists because the totals are equal. In step 5 the proportions in each group sum to one. Summation over the opposite labels therefore gives precisely the original probabilities. Splitting a coincident location does not change either mixed moment. In the constant case centering makes both moments zero for every coupling.

\begin{prop}[Number of calls]\label{prop:calls}
After constructing the two endpoint couplings, at most $2H-3$ lexicographic transportation calls suffice when $H\ge2$. No call is needed when $H=1$.
\end{prop}
\begin{proof}
The two endpoints constructed in step 2 are the unique minimizer and maximizer of $B$ on the merged lists. Suppose inductively that $p,q$ are known upper vertices. The feasible point $p$ gives gain zero, so the only other outcome in step 4 is a positive gain.
The upper boundary is concave. Outside the abscissa interval the extended chord lies above or on the graph, by the secant slope inequality. Hence strict improvement must occur inside. The secondary objective selects the leftmost point on the maximizing face, which is a vertex. In the equality case the entire intervening graph lies on the chord. Each successful split therefore discovers one new vertex and the final intervals are exactly the $H-1$ upper edges. There are $H-2$ splits. This proves the claim.
\end{proof}
Step 5 is optimal by convexity of $A+2B^2$ on each of the recovered segments and \eqref{red}. To finish the complexity proof we must control the numbers used in each call.

\subsection{Scaling and exact tie breaking}\label{sec:bits}
Let $M$ be the product of the input probability denominators and $Q$ the corresponding product for the uncentered locations. Use $a_i,b_j$ temporarily for the original locations. Put $R'_i=Mr_i$, $S'_j=Ms_j$, $C=MQ$, and
\[
 X_i=MQa_i-\sum_h R'_h Q a_h,\qquad
 Y_j=MQb_j-\sum_\ell S'_\ell Q b_\ell,\qquad z_{ij}=X_iY_j .
\]
Thus $X_i=Cx_i$, $Y_j=Cy_j$ for centered locations. All displayed scaled quantities are integers. With $F=MP$ write
\[
 U=\sum_{ij}F_{ij}z_{ij}=MC^2B,\qquad
 V=\sum_{ij}F_{ij}z_{ij}^2=MC^4 A,\qquad
 J=\frac{MV+2U^2}{M^2C^4}.
\]
The transportation polytope with margins $R',S'$ has integer vertices. Its vertex supports cannot have cycles, since an alternating perturbation would be feasible in both directions. A leaf in any support forest carries its remaining row or column total, and induction gives integrality. A linear optimum and a lexicographic linear optimum can both be taken at such vertices.

\shead{One integer cost per cell}
In $(U,V)$ coordinates let $\Delta U=U_q-U_p$ and $\Delta V=V_q-V_p$. Let $U_{\min},U_{\max}$ be the two endpoint abscissas. Minimize over the scaled transport tables the cost with entries
\begin{equation}
 c_{ij}=z_{ij}-K\big[\Delta U z_{ij}^2-\Delta V z_{ij}\big],
 \qquad K=U_{\max}-U_{\min}+1 .
 \label{eq:intcost}
\end{equation}
The endpoints have integer $U,V$ because the greedy matching routines on integer margins send integer amounts. At later steps the solver below returns an integral flow. Consequently the bracketed primary totals at two vertices either agree or differ by at least one. The largest possible secondary difference is $K-1$. Thus the minimum implements \eqref{eq:chord} exactly. This vertex argument also suffices if a solver returns a point inside an optimal face, by decomposing it into optimal vertices. The two coordinate scalings multiply the original chord functional by the single positive constant $M^2 C^6$. In particular, the gain test in a call uses the sign of the integer
\[
  \Delta U(V_h-V_p)-\Delta V(U_h-U_p)
\]
for the returned point $h$, so neither slopes nor tolerances need to be computed.

\shead{Bit lengths}
The bit lengths of $M$ and $Q$ are bounded by sums of input lengths. The same $M,Q$ can be retained after merging equal locations. All entries of an integral flow lie in $[0,M]$. Each recorded $U,V$ is computed anew from that flow and the original scaled data. In particular the chord normals do not involve a product of previously computed slopes. Fixed-degree products and sums of at most $O(mn)$ terms show that the integer costs, stored vertices, objective numerators, and denominators have $O(L+\log(mn+1))$ bits. Final rational reduction uses integer greatest common divisors. The unsquared distance can be reported symbolically as the nonnegative square root of the returned rational.
\subsection{Solving a linear transportation problem in bit-polynomial time}\label{sec:flow}
We give the details of a binary scaling and shortest-path procedure following the residual flow method in \cite{scaling}. For fixed integer costs $c_{ij}$ minimize $\sum_{ij}c_{ij}F_{ij}$ with the prescribed nonnegative integer margins. Put $v=m+n$. Build one sparse reference table $G$ by successively matching the first remaining row and column and exhausting at least one. It has at most $v-1$ positive entries.

\begin{lem}[A unit change in the margins]\label{lem:unit}
Suppose $F$ is integral and optimal for its current margins. Give each row-to-column arc cost $c_{ij}$ and unlimited capacity. Give the reverse arc cost $-c_{ij}$ and capacity $F_{ij}$, omitting arcs of zero capacity. To raise row $i$ and column $j$ totals by one, send one unit on a shortest residual path from row $i$ to column $j$. The new table is optimal for the enlarged margins.
\end{lem}
\begin{proof}
No negative residual cycle can exist, since augmenting it would improve $F$. A shortest simple path exists because the direct arc exists and cycles can be erased. Positive residual capacities are at least one. For any competitor for the new margins, its difference from $F$ gives a residual flow of value one from $i$ to $j$, with the correct signs on the reverse arcs. It decomposes into paths of total weight one and nonnegative-cost cycles. Its extra cost is therefore at least the chosen path cost. This argument also covers real-valued competitors.
\end{proof}

\shead{Scaling the reference table}
Start at zero. Read the entries of $G$ in parallel, from the highest binary position down to the lowest, with leading zeros. At each position double the current flow. Then for each entry $G_{ij}$ whose next bit is one, perform the unit change of Lemma~\ref{lem:unit}. After each position, the current margins equal the margins of the table of binary prefixes of $G$. Doubling preserves optimality by scaling both the feasible set and the objective. The lemma preserves it for each next bit. At termination we have exactly the desired margins. The reference table specifies which margins to update, without prescribing the arcs used by the optimum.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
There are at most $(v-1)\lceil\log_2(M+1)\rceil$ unit updates per call. Bellman--Ford uses $O(vN)$ operations per update. A breadth-first search on tight arcs selects a simple shortest path. Intermediate finite distance labels represent walks of polynomially many arcs, so their bit lengths exceed the maximum cost bit length by at most $O(\log(vN+1))$. Flows never exceed $M$.

Combining Proposition~\ref{prop:calls} with Theorem~\ref{thm:shadow} gives $O(N^6)$ calls. For example the flow work takes $O(v^2N^7\lceil\log_2(M+1)\rceil)$ integer operations with polynomial bit lengths. Sorting, preprocessing, the remaining moment arithmetic, output splitting and reduction of fractions all take polynomial bit time. More explicitly, $v=O(L)$, $N=O(L^2)$ and $\lceil\log_2(M+1)\rceil=O(L)$. The flow work thus requires at most $O(L^{17})$ integer operations, each on $O(L)$ bits. This loose estimate suffices since elementary binary arithmetic is polynomial in the bit length. Comparing the resulting $D^2$ with a rational threshold uses exact cross multiplication. The optimization and exact-value problems are in $\mathsf{FP}$, and the decision problem is in $\mathsf P$.
\end{proof}

The call count also permits the use of a strongly polynomial minimum-cost flow algorithm \cite{orlin}. One can first optimize the primary objective, obtain potentials from the residual graph and then minimize the secondary objective over the tight arcs. Complementary slackness identifies the feasible tables on those arcs with the primary optimal face. The preceding binary implementation suffices for Theorem~\ref{thm:main}.

\subsection{A certificate of global optimality}\label{sec:cert}
For each pair of consecutive stored points $p,q$, compute $d_B,d_A$ as in Section~\ref{sec:search}. The certificate gives numbers $u_i^{pq},v_j^{pq}$ such that
\begin{align}
 u_i^{pq}+v_j^{pq}&\ \ge\ d_B x_i^2y_j^2-d_Ax_i y_j \quad\text{for every }i,j,\label{eq:dual1}\\
 \sum_i r_i u_i^{pq}+\sum_j s_jv_j^{pq}
  &=d_B A_p-d_A B_p.\label{eq:dual2}
\end{align}
The verifier checks these equalities and inequalities by rational arithmetic, strict increase of the recorded $B$ coordinates, and that their two endpoints are the extremal covariances computed by ordered rank matching.

\begin{prop}[Global certificate]\label{prop:cert}
Suppose the checks above pass for a list of at least two points. A feasible table $P_*$ attaining $\max_{p}(A_p+2B_p^2)$ is globally optimal, even if the verifier has no prior information about attainability of the other listed points.
\end{prop}
\begin{proof}
For every feasible $P$, multiply \eqref{eq:dual1} by $P_{ij}$ and sum. Using \eqref{eq:dual2} shows
\[
 d_B A(P)-d_A B(P)\le d_B A_p-d_A B_p.
\]
Take the consecutive pair enclosing $B(P)$ and write $B(P)=(1-t)B_p+tB_q$ with $0\le t\le1$. Since $d_B>0$, the inequality gives $A(P)\le(1-t)A_p+tA_q$. Hence
\[
 J(P)\le (1-t)(A_p+2B_p^2)+t(A_q+2B_q^2)\le J(P_*).
\]
\end{proof}
For a one-point chain the verifier requires a constant marginal, for which $J=0$ after centering. It also checks the full table on the original labels for nonnegativity, both sets of margins, and the reported distortion by \eqref{red}.

\shead{Extracting the certificate}
On a finished chord, let $w_{ij}=\Delta U z_{ij}^2-\Delta V z_{ij}$ from \eqref{eq:intcost}. The returned flow is optimal for the primary cost alone. Build its residual graph with forward costs $-w_{ij}$. Let $d$ be shortest-path distances from an artificial zero-cost source connected to every node. No negative cycle exists. The forward arc implies $d(i)-d(j)\ge w_{ij}$, writing $i$ for a row node and $j$ for a column node. A positive flow supplies the reverse inequality. Thus $d(i),-d(j)$ are integer potentials tight on the support. Divide both by $MC^6$ to obtain \eqref{eq:dual1}--\eqref{eq:dual2}, since $d_B=\Delta U/(MC^2)$ and $d_A=\Delta V/(MC^4)$. The extra shortest-path pass per chord leaves the polynomial bit bound unchanged.
Appendix~\ref{sec:ex} illustrates the cycle count and the dual inequalities on a weighted example.

\section{A binary target and arbitrary scalar maximization}\label{sec:binary}
\subsection{A one-parameter description of all optimal assignments}\label{sec:scalar}
In this subsection and the next $\nu=\tfrac78\delta_0+\tfrac18\delta_1$. Let $\psi\in C^1[-1,1]$ satisfy $|\psi|\le2$ and $\psi'>-8$. For $|z|\le2$ define
\[
 p=\tfrac18,\quad w(u)=u/6+\psi(u)/48,\qquad
 L(u)=w(u)-1/2,\quad R(u)=w(u)+1/2 .
\]
Choose a mixture component with probabilities $p,1-2p,p$. Use $L(U),m(V),R(U)$ as the three conditional distributions, where $U$ is uniform on $[-1,1]$, $V$ is uniform on $[0,1]$, and
\[
 a=L(1),\quad b=R(-1),\qquad
 m(v)=a+(b-a)v+6\big[z/48-(a+b)/2\big]v(1-v).
\]
These three increasing pieces join continuously. Indeed $b-a\ge7/12$ and the absolute value of the quadratic correction coefficient is at most $1/2$. The middle mean is $z/48$ because $\int_0^1 v(1-v)\dd v=1/6$. Thus $\mu$ has a density on a single interval. Its quantile consists of the three pieces after affine rescaling of the rank.

\begin{thm}[Exact scalar reduction]\label{scalar}
For $s\in[-1,1]$ assign $Y=1$ to the part $u<s$ of the left piece and $u>s$ of the right piece. Set $Y=0$ elsewhere. The selected mass is $p(s+1)/2+p(1-s)/2=p$, so this is a coupling. Let $V_s$ be its squared distortion. Every optimal coupling is of this form, and
\begin{equation}
 V_s=V_0+\frac1{128}\int_0^s(\psi(u)-z)\dd u,\qquad
 D^2=\min_{-1\le s\le1}V_s .
 \label{scalarV}
\end{equation}
\end{thm}
\begin{proof}
Center the variables, writing $\xi=X-\E X$. By \eqref{red} and \eqref{eq:linearize}, an optimizer maximizes $J=A+2B^2$ and hence also its linearization. For this binary target, the difference between assigning 1 and 0 at $\xi$ is
$(1-2p)\xi^2+4B\xi$, where $B=\E[\xi Y]$. The coefficient $1-2p$ is $(1-p)^2-(-p)^2$. Each level of the strictly convex quadratic contains at most two points and hence has zero source mass. Assigning mass $p$ to its largest values uniquely selects two tails, possibly one empty. Indeed swapping equal mass from a lower selected level to a higher omitted one improves the linear reward. Neither selected tail can exceed $p$, giving precisely the displayed family of cuts.

Write $\bar w=\tfrac12\int_{-1}^1w$ and $\mu_1=2p\bar w+(1-2p)z/48$. Since the two selected pieces together cover the full $u$-interval once,
\[
 B(s)=\frac p2\left[\int_{-1}^s(L(u)-\mu_1)\dd u+
        \int_s^1(R(u)-\mu_1)\dd u\right]=p(\bar w-\mu_1-s/2).
\] Moving the boundary adds $p\,\dd s/2$ at $L(s)$ and removes the same mass at $R(s)$. Hence
\[
 J'(s)=-p\big[(1-2p)(w(s)-\mu_1)+2B(s)\big]
       =-\frac{\psi(s)-z}{512}.
\]
The cancellation uses $(1-2p)/6=p$ and the definition of $\mu_1$. Since $K_0$ is independent of the assignment, $V_s'=-4J'(s)$. Integration from zero to $s$ proves \eqref{scalarV}.
\end{proof}

\subsection{A reduction and a rational quintic}
Given any $f\in C^2[-1,1]$, choose $\kappa>0$ with $\kappa\|f'\|_\infty\le2$ and $\kappa\|f''\|_\infty<8$. Taking $z=0,\ \psi=-\kappa f'$ yields
\begin{equation}
 \boxed{D^2=V_0-\tfrac{\kappa}{128}
     \big(\max_{[-1,1]} f-f(0)\big).}
 \label{arbitrary}
\end{equation}
The reference cost $V_0$ uses just the prescribed split at zero, hence ordinary moments over fixed rank intervals. Every optimizing cut gives a maximizer of $f$ and conversely. This identity is a reduction between exact functionals. By itself it is not a lower bound for a particular class of expressions.

\shead{A small exact obstruction}
Take $\psi(u)=u+u^5$ and $z=1/2$. In \eqref{scalarV} the unique minimizer $s_*$ is the real root of $s^5+s=1/2$. The source quantile has three polynomial pieces with rational coefficients. Integration at $s=0$ gives
\[
 V_0=\frac{2151757693792631}{16693596625305600},\qquad
 D^2=V_0+\frac{s_*^2}{384}-\frac{5s_*}{1536}.
\]
For the second equality use $s_*^6=s_*/2-s_*^2$. To reproduce the first, let $M_j=\E X^j$ and $T_j=\E[X^j\ind_{\{Y=1\}}]$ before centering at the zero cut. Integrating monomials in the three quantile pieces gives
\begin{align*}
 M_j&=\tfrac p2\int_{-1}^1(L^j+R^j)\dd u+(1-2p)\int_0^1m(v)^j\dd v,\\
 T_j&=\tfrac p2\left(\int_{-1}^0L^j\dd u+\int_0^1R^j\dd u\right).
\end{align*}
The factor $(Y-Y')^2$ is one precisely on the two opposite-label events. Conditioning on them in \eqref{eq:gw} gives
\begin{align*}
 V_0={}&2M_4-8M_3M_1+6M_2^2+2p(1-p)\\
       &-4\big[(1-p)T_2+p(M_2-T_2)-2T_1(M_1-T_1)\big].
\end{align*}

Put $f_*(S)=S^5+S-1/2$. Modulo 7 this becomes $S^5+S+3$, coprime to $S^{49}-S$, so it is irreducible. Modulo 13 it is
\[
 (S^2+S+2)(S^3-S^2-S+3)
\]
with neither factor having a root. The cycle types $(5)$ and $(2,3)$ force $S_5$ by the group argument in Section~\ref{sec:five}. Since the displayed expression for $D^2$ is a nonconstant quadratic in an element of prime degree five, $\mathbb Q(D^2)=\mathbb Q(s_*)$. The value therefore cannot be obtained from rational data by arithmetic and radicals.

\subsection{An exponential example with a fixed binary target}\label{sec:binaryexp}
The quintic ceases to be an obstruction if a formula can solve arbitrary polynomial equations. To obtain a stronger conclusion with a binary target, change the target to
$\nu=(193/194)\delta_0+(1/194)\delta_1$.
In Section~\ref{sec:scalar} replace $p$ by $1/194$, replace the coefficient $1/6$ of $u$ in $w$ by $p/(1-2p)=1/192$, and choose
\[
 \psi(u)=e^u-1-u/4,\qquad
 w(u)=\frac{e^u-1}{48},\qquad
 \psi(-1)<z<\psi(1).
\]
Retain the formulas for $a,b,m,L,R$ and use masses $p,1-2p,p$. The derivative $\psi'(u)=e^u-1/4$ is positive on $[-1,1]$ and $|\psi|<2$. The joining middle polynomial is strictly increasing since $b-a>0.9$ and the correction coefficient has absolute value below $0.4$. Both the CDF and quantile of the source have elementary pieces. Since $(1-2p)/192=p$, the linear term in $s$ cancels in the same first variation. Repeating the computation of Section~\ref{sec:scalar} with this $p$ gives
\[
 \frac{\partial V_s(z)}{\partial s}=c(\psi(s)-z),\qquad
 c=\frac{p(1-2p)}{12}>0 .
\]
The unique optimizer has $s(z)=\psi^{-1}(z)$. If $V(z)$ denotes the optimum then
\[
 s(z)=\frac{V_0'(z)-V'(z)}{c}.
\]
Here $V_0$ is a polynomial in $z$ since the only parameter dependence is affine in the middle piece. To see the recovery identity, integrate the displayed first variation from zero to $s(z)$ and differentiate with respect to $z$. The moving endpoint contributes zero because $\psi(s(z))=z$. We verify directly the three hypotheses needed for the transposition argument of Section~\ref{sec:infinite}.

\shead{Simple and separated critical values}
The critical points are $u_k=-\log 4+2\pi i k$ with second derivative $1/4$. Their values $-3/4-u_k/4$ are distinct and locally finite.

\shead{No finite asymptotic values}
If $|u|\to\infty$ along a path with $\psi(u)$ bounded, then $e^u=u/4+O(1)$. Consequently $\Re u=\log|u|-\log 4+o(1)$ and $|\Im u|\to\infty$. The sign of $\Im u$ is eventually fixed, so $e^{i\Im u}\to i$ or $-i$. An unbounded continuous argument on a tail cannot have such a limit, by taking a local logarithm. This is a contradiction.

\shead{Infinitely many sheets}
For positive integers $k$ put $u_k^*=\log(\pi k/2)+i(2\pi k+\pi/2)$. On $|v|=1/4$,
\[
 \psi(u_k^*+v)-z=(i\pi k/2)(e^v-1)+O(\log k).
\]
The leading term dominates uniformly. Rouch\'e's theorem gives a root in each disk for all sufficiently large $k$. The inverse therefore has the full group of finite-support permutations as in Section~\ref{sec:infinite}. By Section~\ref{sec:degree} it cannot belong to $\GG$, and the recovery identity gives the same conclusion for $V$ on every open subinterval.
\section{Two absolutely continuous marginals and a single cut}\label{sec:blocks}
We next remove the atoms from the target. The construction will also be used in the proof of Theorem~\ref{momentlower}. A small component at a distant location fixes the sign and size of $B_\pi$ at an optimum. The exchange inequalities then determine the ordering within four middle assignments.
\subsection{The marginal laws}
Fix $q=10^{-4}$, $0<p,h\le10^{-10}$, $w=1-q-2p$ and $|t|\le1/4$. For $0<u<1$ put $e_h(u)=h(u-1/2)$, $a(u)=1+hu$, $b(u)=2+hu$. A component of mass $m$ with local quantile $f$ contributes $m\,\operatorname{Law}(f(U))$, with $U$ uniform on $(0,1)$. Write $\bar f=\int_0^1 f$. The two rightmost columns list components before sorting each marginal. The letters $L,R$ now denote local quantiles on $(0,1)$.
\[
\begin{array}{ccll}
 \toprule
 &\text{mass}& X & Y\\
 \midrule
 \text{bulk}&w&X_0+e_h(u)&Y_0+e_h(u)\\
 \text{middle}&p&L(u)&a(u)\\
 \text{middle}&p&R(u)&b(u)\\
 \text{anchor}&q&10+t+e_h(u)&10+e_h(u)\\
 \bottomrule
\end{array}
\]
Choose $X_0,Y_0$ to center the marginals,
\[
 X_0=-[q(10+t)+p(\bar L+\bar R)]/w,\qquad
 Y_0=-[10q+p(3+h)]/w .
\]
The functions $L,R$ are strictly increasing, piecewise smooth with strictly positive slopes and finitely many possible upward jumps. Require
\begin{equation}
 |L(u)+151/150|<10^{-4},\qquad |R(u)-149/150|<10^{-4}.
 \label{ranges}
\end{equation}
These laws have densities. Their ordered blocks are $L$, bulk, $R$, anchor for $X$, and bulk, $a$, $b$, anchor for $Y$. In particular the two middle rows of the table do not prescribe a coupling.

\subsection{Every optimizer is described by one cut}
\begin{lem}\label{cut}
In every optimizer the two bulk components match in increasing order, as do the two anchors. The middle part has the following form for some $s\in[0,1]$. Each row below carries mass $p\,\dd u$ on the indicated interval.
\begin{equation}
\begin{array}{ccl}
 \toprule
 X & \text{range of }u & Y\\
 \midrule
 L(u)&0<u<s & b(1-u)\\
 L(u)&s<u<1 & a(1-u)\\
 R(u)&0<u<s & a(1-s+u)\\
 R(u)&s<u<1 & b(u-s)\\
 \bottomrule
\end{array}
\label{plan}
\end{equation}
Each $s$ gives a feasible law $\pi_s$. Consequently the global maximum is exactly $\max_{0\le s\le1}J_{\pi_s}$, and
\begin{equation}
 H_s:=\pi_s((-\infty,0]\times(-\infty,3/2])=w+p(1-s).
 \label{H}
\end{equation}
\end{lem}
\begin{proof}
Both bulk centers lie in $(-0.0011,-0.0009)$. Direct bounds give $a_2,b_2<0.011$, hence $|4B_\pi|<0.044$. In each marginal the three magnitude groups bulk, middle and anchor have gaps greater than $0.9$. If two pairs reverse the order of these groups, $(x^2-x'^2)(y^2-y'^2)<0$ and $|(x+x')(y+y')|>0.81$. This violates \eqref{swap}. The three groups have matching total masses, so mass exiting the first group would require mass entering it from a later group. Deleting the first and repeating proves separation.

The anchor contribution and the small sizes of the other terms now give
$0.0097<B_\pi<0.0103$. Indeed the anchor term is between $0.00974$ and $0.01026$, the bulk term is positive and below $0.000002$, and the middle term has absolute value below $5p$. Within the bulk or anchor \eqref{swap} forces increasing order.

For two sources in $L$ the bracket in \eqref{swap} is at most $-2\cdot2+4(0.0103)<0$, forcing decreasing order. For two sources in $R$ the bracket is positive, forcing increasing order. With one source in each block, the sum of their locations is within $0.0002$ of $-1/75$. The two remaining signs follow from
\begin{align*}
 4(0.0097)-(1/75+0.0002)(2+2h)&>0 &&\text{for two targets in }a,\\
 4(0.0103)-(1/75-0.0002)4&<0 &&\text{for two targets in }b.
\end{align*}
Thus $L$ receives the lower part of $a$ and the upper part of $b$.

Let $ps$ be the mass sent from $L$ to $b$. The four order restrictions force precisely \eqref{plan}, since an increasing pairing of two atomless pieces matches their local ranks, and a decreasing one reverses them. The ranges in each target block partition $(0,1)$, proving feasibility. Only the bulk and the part of $L$ sent to $a$ contribute to \eqref{H}.
\end{proof}

\subsection{The value determines the cut by differentiation}
Write $A(s),B(s),J(s)$ for \eqref{plan} with its bulk and anchor included. The dependence on $t$ will often be implicit. For the remainder of this section and Section~\ref{sec:analytic}, and at the baseline in Section~\ref{sec:knots}, impose
\begin{equation}
 L=(1-h)R+h\bar R-2 .
 \label{relation}
\end{equation}
Let $z(t)=B(0)$, an affine function of $t$. In fact
\begin{align}
 z(t)&=w X_0Y_0+10q(10+t)+(1-2p)h^2/12 \notag\\
     &\quad+p\int_0^1[L(u)a(1-u)+R(u)b(u)]\dd u ,
 & z'(t)&=\alpha=q(10-Y_0)>0. \label{param}
\end{align}
Differentiating the four intervals of \eqref{plan} at a continuity point gives
\[
 B'(s)/p=L(s)-(1-h)R(s)-h\bar R=-2.
\]
Here primes on $A,B,J$ refer to $s$. The first term comes from the changing target of $L(s)$, the second from $a(1)-b(0)$ at $R(s)$, and the third from the shifts of the two right-hand pairings. Thus $B(s)=z(t)-2ps$.

Similarly put $M(s)=3+2h(1-s)$, $N=(1+h)^2-4$ and
\begin{align}
 W(s)&=\int_0^s R(u)^2 a(1-s+u)\dd u+
       \int_s^1 R(u)^2 b(u-s)\dd u , \notag\\
 F(s)&=\frac{M(s)L(s)^2+N R(s)^2-2hW(s)}8,
 & g(s)&=F(s)+2ps . \label{F}
\end{align}
Here $M=b(1-s)^2-a(1-s)^2$ and $N=a(1)^2-b(0)^2$. The boundary of the left assignments in \eqref{plan} contributes $pML(s)^2$ to $A'(s)$, and the right boundary contributes $pNR(s)^2$. In both right integrals the derivative of the assigned target with respect to $s$ is $-h$. The derivative of its square thus contributes $-2phW(s)$ after integration. Collecting the three terms gives
\[
 A'(s)=8pF(s),\qquad
 J'(s)=A'(s)+4B(s)B'(s)=8pF(s)-8p[z(t)-2ps].
\]
In particular,
\begin{equation}
 J'(s)=8p[g(s)-z(t)].
 \label{deriv}
\end{equation}
These integral identities persist across finitely many jumps by absolute continuity.

Suppose $g$ is smooth with $g'<0$ and $g(1)<z(t)<g(0)$. Then there is a unique optimizer, with $s(t)=g^{-1}(z(t))$. Let $V(t)=D^2$ and $V_0(t)=K_0-4J(0)$. The latter is a polynomial in $t$ because only translations of two outside blocks depend on $t$. By \eqref{deriv} and the zero boundary contribution at the upper integration limit,
\begin{equation}
 V=V_0-32p\int_0^{s(t)}[g(u)-z(t)]\dd u,\qquad
 \boxed{s(t)=\frac{V'(t)-V_0'(t)}{32p\alpha}.}
 \label{recover}
\end{equation}
Thus a formula for the value in any class closed under differentiation would also determine the inverse. This step is needed because a difficult optimizer by itself would say little about the complexity of the optimal value.
\section{Obstructions to explicit formulas}\label{sec:analytic}
\subsection{Elementary families with a unique maximum}\label{sec:real}
Set $\epsilon=10^{-5}$ and $h=\epsilon^2=10^{-10}$, allow $0<p\le h$, and set
\begin{equation}
 R(u)=149/150+\epsilon\psi(u),\quad
 \psi(u)=u+u^d\ (d\ge2)\quad\text{or}\quad \psi(u)=\exp(u).
 \label{families}
\end{equation}
Use \eqref{relation} for $L$. In either case $0\le\psi\le3$ and $\psi'\ge1$. Condition \eqref{ranges} holds. For the exponential example all marginal CDF pieces are affine or logarithmic on their supports, and all quantile pieces are affine or exponential.

\shead{Checking the real global maximum}
From \eqref{F}, $W'=-(1-h)R^2-h\int_0^1R^2$. Hence
\[
 8F'=-2hL^2+2M L(1-h)R'+2N RR'
   +2h\left[(1-h)R^2+h\int_0^1 R^2\right].
\]
Since $L<-1$, $R>0.99$, $M\ge3$, $N<-2.99$ and $R'\ge\epsilon$, this gives $g'=F'+2p<-\epsilon$. The quantity $F$ differs by less than $3h$ from its expression with $h$ set to zero while keeping $R$ fixed. Indeed $|L-(R-2)|\le3\epsilon h$, $|M-3|\le2h$, $|N+3|\le3h$ and $|W|<2.1$. That expression is
\[
 \tfrac38\big[(R-2)^2-R^2\big]=0.01-\tfrac32\epsilon\psi .
\]
Thus $0.00995<g<0.01001$. Formula \eqref{param} gives $z(-1/4)<0.00976$ and $z(1/4)>0.01024$. The interval
\[
 \mathcal I=\{t\in(-1/4,1/4):g(1)<z(t)<g(0)\}
\]
is nonempty. When $d=2$ and $p=h$, $g(1)<0.00999<g(0)$ by the same estimates. Equation \eqref{recover} applies throughout $\mathcal I$.

\shead{Separating the critical values}
Fix $\psi$. The entire function $F$ in \eqref{F} is independent of $p$. For all but at most countably many values of $p$, every critical point of $g(s)=F(s)+2ps$ is simple and all its critical values are distinct. Indeed $F''$ is not identically zero in the cases below. Its zeros give only countably many excluded slopes. Off them, the solutions to $F'(s)=-2p$ are locally analytic branches $s_i(p)$. For two distinct branches the derivative of the difference of critical values is $2(s_1-s_2)\ne0$. Equalities are isolated. The space of triples $(p,s_1,s_2)$ with distinct simple critical points has a countable cover by such branch charts, as a subspace of $\CC^3$. This proves countability.
\subsection{A rational instance of degree five}\label{sec:five}
Set $\epsilon=10^{-5}$, $h=p=\epsilon^2$ and
\[
 R(u)=149/150+\epsilon(u+u^2),\qquad
 L=(1-h)R+h\bar R-2 .
\]
Take the unique rational $t_0$ with $z(t_0)=999/10^5$ in \eqref{param}. Its value is about $-0.0109991$. The marginal quantile pieces have rational coefficients, degrees at most two, and rational endpoints. Section~\ref{sec:real} gives $t_0\in\mathcal I$, so the critical cut is the unique global optimizer.

\begin{thm}\label{five}
For these two absolutely continuous laws, $D^2$ has degree five over $\mathbb Q$. Its normal closure has group $S_5$. Neither $D^2$, $D$ nor the optimal probability $H_s$ in \eqref{H} is expressible by radicals over $\mathbb Q$.
\end{thm}
\begin{proof}
Form the monic polynomial $P(S)$ by dividing $g(S)-999/10^5$ by its leading coefficient. All terms in \eqref{F} are polynomials with rational coefficients. The leading coefficient before normalization is $-h\epsilon^2(1-h)(1-h-1/5)/4$. Direct reduction gives
\begin{align*}
 P\bmod 7&= S^5-S^4-2S^3-3S^2-S+3=:P_7,\\
 P\bmod17&=(S^2+5S-3)(S^3-4S^2+7S-3).
\end{align*}
The first is irreducible since $\gcd(P_7,S^{49}-S)=1$, excluding factors of degrees one and two. Both factors modulo 17 have no root there, so the reduction is square-free of type $(2,3)$. Dedekind's cycle theorem \cite{ded} gives a 5-cycle and an element whose cube is a transposition. The conjugates of this transposition by the 5-cycle give the edges of a connected graph on five letters. They generate $S_5$. The rational monic coefficients are integral at both primes, or one can clear other denominators by scaling the variable by a unit at both primes.

Let $s_*$ be the root in $(0,1)$. By \eqref{recover}, $V(t_0)$ differs from a nonzero rational multiple of $I(s_*)$ by a rational number, where $I(S)=\int_0^S P(u)\dd u$. Division modulo 7 gives
\[
 I\bmod (7,P_7)=-3S^4+2S^3-3S^2+2S-2 .
\]
Thus the rational remainder is nonconstant, and $I(s_*)$ cannot be rational. Since $[\mathbb Q(s_*):\mathbb Q]=5$ is prime, $\mathbb Q(V(t_0))=\mathbb Q(s_*)$. The subgroup $A_5$ is simple nonabelian, so radicals cannot suffice. Squaring would recover $D^2$ from $D$, and \eqref{H} recovers $s_*$ from $H_s$.
\end{proof}
For orientation, the root and value are approximately $s_*=0.457430305454396$ and $D^2=9.67252783715947\cdot10^{-6}$. The field argument uses only rational arithmetic and the two modular reductions.

\subsection{The monodromy criterion and the polynomial family}\label{sec:degree}
We use the following standard result of Khovanskii \cite[Theorems 8 and 11]{kh}. For an analytic function that can be continued with at most countably many singular points, let $G$ act on its germs at a regular basepoint by analytic continuation around loops avoiding the singular set. Let $H$ be the stabilizer of the chosen germ. A necessary condition for membership in $\GG$ is that there be a finite chain
\begin{equation}
 G=G_0\supseteq G_1\supseteq\cdots\supseteq G_j\subseteq H
 \label{series}
\end{equation}
where $G_{i+1}$ is normal in $G_i$ and every quotient $G_i/G_{i+1}$ is finite or abelian. If algebraic solves are restricted to degree at most $k$, each finite nonabelian quotient must be isomorphic to a subgroup of $S_k$ in such a chain. We use the condition on the \emph{pair} $(G,H)$, since solvability of an abstract group alone would not be the appropriate test in the infinite case.

\begin{prop}\label{poly}
For $\psi=u+u^d$ and all $p$ outside a countable exceptional set, the inverse in \eqref{recover} has monodromy $S_{2d+1}$. For $k<2d+1$ the value cannot be represented by $k$-quadratures on any open part of $\mathcal I$.
\end{prop}
\begin{proof}
The coefficient of $s^{2d+1}$ in $g$ is
\[
 -h\epsilon^2(1-h)\big(1-h-1/(2d+1)\big)/4\ne0,
\]
by \eqref{F} or its derivative. Put $n=2d+1$. Section~\ref{sec:real} gives simple critical points with distinct critical values. Around each finite critical value exactly two branches exchange. The inverse covering is connected since deleting the preimages of the critical values removes only finitely many points from the plane. Loops around the finite critical values generate its monodromy. A transitive group generated by transpositions is $S_n$, by taking the graph whose edges are these transpositions.

Intersect any proposed chain with $A_n$. This group is simple nonabelian for $n\ge5$ and has order $n!/2>k!$. If a term contains $A_n$, the next must contain it too, since it cannot inject into an allowed quotient. The stabilizer of one sheet does not contain $A_n$. This contradicts \eqref{series}. Finally \eqref{recover} transfers the obstruction to $D^2$, and squaring transfers it to $D$.
\end{proof}
For $d=2,p=h$ in Section~\ref{sec:five}, one can dispense with genericity. The resultant of $P_7(S)-v$ and $P_7'(S)$ is $3v^4-v^3+2v+2$ modulo 7, coprime to its derivative. Thus the four critical values in characteristic zero are distinct and the critical points are simple. The value as a function of $t$ fails even the degree-four quadrature test.
\subsection{The exponential family}\label{sec:infinite}
\begin{thm}\label{inf}
For $\psi(u)=\exp u$ and every $p\in(0,h]$ outside a countable set, none of $D^2,D,H_s$ belongs to $\GG$ on any nonempty open subinterval of $\mathcal I$.
\end{thm}
\begin{proof}
Writing $r=149/150$, $L(s)=\ell_0+(1-h)\epsilon e^s$, equation \eqref{F} gives
\[
 g(s)=sP(e^s)+Q(e^s),\qquad
 P(v)=2p+\tfrac h4\big[h\ol{R^2}+(1-h)r^2-
           (\ell_0+(1-h)\epsilon v)^2\big],
\]
where $Q$ is a polynomial of degree at most two. Indeed
$W(s)=\int_0^1 R(u)^2 b(u-s)\dd u-(1-h)\int_0^s R(u)^2\dd u$.
Here $P$ is quadratic with nonzero leading coefficient, and $F''\not\equiv0$. Exclude the slopes in Section~\ref{sec:real} and the finitely many $p$ for which $P(0)=0$ or the discriminant of $P$ vanishes. Thus its two roots are simple and nonzero.

\smallskip\noindent\emph{There are no finite asymptotic values.}
If $|s|\to\infty$ and $g(s)$ stays bounded, then $v=e^s$ stays bounded, since $\deg Q\le\deg P$ and $|sP(v)|$ dominates for large $|v|$. Thus $P(v)\to0$. Along a continuous escaping path, $v$ must tend to one of the two nonzero roots. A local logarithm there gives $s=\log v+2\pi i k$ with constant $k$ on the tail, a contradiction. Moreover no sequence of critical points can escape with bounded image. On a subsequence $v\to v_0$ with $P(v_0)=0$, the term $svP'(v)$ in $g'=P(v)+svP'(v)+vQ'(v)$ would be unbounded. Critical values are therefore locally finite.

\smallskip\noindent\emph{The inverse has infinitely many sheets.}
Fix a regular value $z$ and a root $v_0$ of $P$. Around $\log v_0+2\pi i k$ take disjoint small disks of the same radius. On the circles $|P(e^s)|$ is bounded below uniformly. For large $|k|$, Rouch\'e's theorem compares $g(s)-z$ with $sP(e^s)$ and gives a root in each disk.

\smallskip\noindent\emph{Each critical value contributes one transposition.}
Local inverses continue along every path avoiding the critical values. At a putative first failure, a bounded subsequence of the lift gives a finite preimage and a local inverse. A lift without a bounded subsequence would give a finite asymptotic value. The same argument at the endpoint of a radial approach to a critical value gives a limit preimage. Indeed a small disk around any limit preimage traps the tail of the lift, since the boundary maps away from the limiting value. Only the two branches meeting at the unique simple critical point are exchanged. All other branches return individually. For each sheet one can take a sufficiently small circle along the approach path, since changing this radius preserves the based homotopy class.

\smallskip\noindent\emph{The monodromy group.}
The preimage of the locally finite critical-value set is locally finite, since a compact set has compact image and each fiber is discrete. Its complement in the plane is path connected. Joining two points in a regular fiber and projecting the joining path proves transitivity. Every loop lies in a bounded disk containing only finitely many critical values and is a product, up to homotopy, of based loops around individual values. Thus the inverse monodromy is generated by transpositions. Their graph is connected by transitivity. Transpositions along finite paths generate the transposition of any two vertices. The group is precisely the group of all permutations of the countably infinite fiber moving only finitely many elements.

Let $A$ denote its subgroup of even permutations. It is infinite, simple and nonabelian. To verify simplicity, any nonidentity element of a normal subgroup belongs to some alternating group on a finite subset of at least five letters. Intersecting with the alternating group on any larger finite subset gives a nontrivial normal subgroup there, so the intersection is the entire finite alternating group. Their union is $A$.

If $G_i$ contains $A$ in \eqref{series}, then $A\cap G_{i+1}$ is normal in $A$. It cannot be trivial since $A$ embeds in no finite or abelian group. Induction would put $A$ inside a point stabilizer, which is impossible. The inverse has at most countably many singular values, since the finite critical values are locally finite and only infinity remains to be added. The theorem of Khovanskii therefore applies.

The affine change $t\mapsto z(t)$ is invertible. On any real open interval we can choose a regular base value avoiding the locally finite set of complex critical values. Thus the real branch $s(t)$ cannot be given by $\GG$ on any such interval. Equations \eqref{H} and \eqref{recover} give the three conclusions.
\end{proof}
This proves Theorem~\ref{thm:class}. In fact $p$ can be any number in $(0,h]$ outside the indicated countable set. The fixed value $p=h$ in Theorem~\ref{five} concerned a polynomial family and was checked separately.

\shead{Additional fixed observations}
This obstruction persists if one supplies all the fixed-rank polynomial observations from Section~\ref{sec:query} as scalar functions of $t$, provided their designs are independent of $t$. Indeed the global rank knots are fixed, and at every rank the two marginal quantiles are affine in $t$. A fixed polynomial observation is a polynomial in $t$. Even a fixed finite measure integral of an entire kernel of finitely many quantile samples is entire in $t$, by locally uniform boundedness on compact subsets, so it too can be supplied. This includes a broader class of data than ordinary moments.

If a new observation is chosen by an arbitrary decoder using earlier real numbers, that choice can be outside $\GG$. The next argument permits such a decoder and uses different instances.
\section{A lower bound for adaptive quantile observations}\label{sec:adaptive}
\noindent We first construct $n$ different candidate cuts with tied optimal scores. Each will be adjustable without changing the relative scores of any other candidates. All supports will be finite unions of intervals with strictly positive, constant densities on their interiors.
The proof has two steps. First we vary the heights of these maxima independently, keeping the quantiles affine in an enlarged list of coordinates. We then show that after any $K$ observations satisfying \eqref{eq:n}, a single sequence of answers is compatible with different values and with different unique optimal assignments.

\subsection{A family with exactly \texorpdfstring{$n$}{n} maximizing cuts}\label{sec:knots}
Fix $n\ge2$, $p=10^{-10}$, $z_*=0.01$, and let $h>0$ be sufficiently small, depending on $n$. Divide $[0,1]$ into $3n$ equal cells of length $\delta=1/(3n)$ with midpoints $c_j$. Three consecutive cells form one block of cuts. Let
\[
 \eta=p\delta/4,\qquad
 (\eta_{3i-2},\eta_{3i-1},\eta_{3i})=(\eta,-\eta,0).
\]
Use \eqref{relation} and on cell $j$ put $R(u)=r_j+h(u-c_j)$. Choose the $r_j$ by the $3n$ equations
\begin{equation}
 \delta^{-1}\int_{\text{cell }j} g(u)\dd u=z_*+\eta_j .
 \label{cells}
\end{equation}
In these equations alone, first allow $h=0$. Formula \eqref{F} becomes $F=3(1-R)/2$, so
\[
 r_j^0=1-\tfrac23(z_*+\eta_j-2p c_j).
\]
These levels are strictly increasing since $2p\delta>|\eta_{j+1}-\eta_j|$. They lie well within \eqref{ranges}. The Jacobian of \eqref{cells} at $h=0$ is $-3I/2$. All entries are polynomial expressions in the levels and $h$. The implicit function theorem gives levels for every sufficiently small $h>0$, retaining positive jumps and positive slopes. Choose $t$ by $z(t)=z_*$, using \eqref{param}. The bounds $z(-1/4)<0.00976$ and $z(1/4)>0.01024$ still follow from \eqref{param}, since they use only \eqref{ranges} and $p,h\le10^{-10}$.

In each open cell, $g'$ tends uniformly to $2p>0$ as $h\to0$ for this fixed $n$. Thus $J$ is strictly convex on each cell. Its increments between successive knots are $8p\delta\,\eta_j$ by \eqref{deriv}. Its only global maxima occur at
\begin{equation}
 s_i=(3i-2)\delta,\qquad i=1,\ldots,n .
 \label{knots}
\end{equation}
At every other knot $J$ equals $J(0)$. The positive gap is $8p\delta\eta$.

\subsection{Changing one candidate without changing the others}
In each three-cell block $i$, vary $L$ alone by $d_i=\theta_i f_i+\beta_i k_i$ supported in that block. We cease to require \eqref{relation} after this variation. For two adjacent cells $I,J$ with the first midpoint $c$, set
\[
 f_{I,J}(u)=\frac{\ind_I(u)-\ind_J(u)}{\delta}
       +\frac{12(u-c)}{\delta^2}\ind_I(u).
\]
Use $f_i$ for cells one and two, $k_i$ for cells two and three. The constant terms integrate to zero. Their first moment is $c-(c+\delta)=-\delta$. The last term integrates to zero by symmetry and has first moment
\[
 \frac{12}{\delta^2}\int_{-\delta/2}^{\delta/2}(c+v)v\dd v=\delta.
\]
Thus $f_i,k_i$ have integral and first moment zero, and each integrates to one on its first cell. Thus the mean of $L$ and the bulk location stay fixed. The variations preserve $B(0)$ because $a(1-u)$ is affine.

Choose $\beta_i$ so that
\begin{equation}
 T_i(\theta_i,\beta_i)=\int_{\text{block }i}
 M(u)\big[2L(u)d_i(u)+d_i(u)^2\big]\dd u=0 ,
 \label{conic}
\end{equation}
where $L$ denotes the baseline. This is one quadratic equation in the two variables. At $(0,0)$ its derivative in $\beta_i$ tends as $h\to0$ to $6(L_2^0-L_3^0)\ne0$, with $L_j^0$ the limiting left levels on the indicated local cells. Decreasing $h>0$ if needed, there is an analytic solution $\beta_i(\theta_i)$ near zero, vanishing at zero. Each parameter ranges independently in a small open interval.

\shead{Exact isolation of each variation}
Put $d_{\rm tot}=\sum_i d_i$ and let $\Delta$ denote the difference after perturbing $L$. Only the part of the left block below $s$ changes its assignment relative to the cut at zero. Since $b(1-u)-a(1-u)=1$ and $b(1-u)^2-a(1-u)^2=M(u)$, we have
\begin{align*}
 \Delta B(s)&=p\int_0^s d_{\rm tot}(u)\dd u,\\
 \Delta[A(s)-A(0)]&=p\int_0^s M(u)\big[2L(u)d_{\rm tot}(u)+d_{\rm tot}(u)^2\big]\dd u .
\end{align*}
Here $\Delta B(0)=0$ by preservation of the first two rank integrals. The supports of the variations have disjoint interiors, so no mixed term between different blocks contributes. A fully traversed block contributes zero to both lines, by $\int d_i=0$ and \eqref{conic}. Thus a variation leaves all relative scores $J(s)-J(0)$ outside its block unchanged.

At the knot $s_i$ only the first cell of the block has switched targets. The derivative of $J(s_i)-J(0)$ with respect to $\theta_i$ at the baseline, divided by $p$, equals
\[
 \int_{\text{first cell}}\!\!\left[2M(u)L(u)+4B(s_i)\right]f_i(u)\dd u .
\]
Here $k_i$ vanishes on the first cell. The displayed derivative has nonzero limit $6L_1^0+4B^0(s_i)$, since $L_1^0$ is near $-1$ and $B^0(s_i)$ is near $0.01$. Reverse the sign of $f_i$ if needed to make the derivative positive. Denote the change in this relative score by $\Delta_i(\theta_i)$. We have $\Delta_i(0)=0$ and $\Delta_i'(0)>0$.

\subsection{A maximum of independent analytic functions}
Take the parameter intervals small enough to preserve \eqref{ranges}, upward jumps and positive slopes. Strict convexity of $J$ on each of the finitely many closed cells persists. Indeed the one-sided polynomial expressions on each cell from \eqref{plan} have uniformly positive second derivatives at the baseline. Their coefficients vary continuously. The gap from the candidate knots to all other knots persists as well.

Writing $\theta=(\theta_1,\ldots,\theta_n)$, we have proved the local identity
\begin{equation}
 \boxed{D^2(\theta)=C(\theta)-4\max_{1\le i\le n}\Delta_i(\theta_i),}
 \label{max}
\end{equation}
where $C=K_0-4J(0)-32p\delta\eta$ is real analytic. Whenever $i$ wins strictly, the optimizer is unique and its probability in \eqref{H} is $w+p(1-s_i)$. The $n$ such probabilities are pairwise distinct.

The global quantile knots in each marginal are fixed. In each rank piece the source quantile is affine in the $2n$ ambient coordinates $(\theta_i,\beta_i)_{i=1}^n$ and the target is fixed. At a rank knot use the left-continuous convention. Therefore \emph{every single observation at a frozen history is a polynomial of degree at most $d$ in the ambient coordinates}. The rank space can have any dimension. Integrating just changes the coefficients. The constraints \eqref{conic} couple only the two coordinates belonging to the same block.

Each of the two varying source components has $3n$ affine pieces with positive slopes and upward jumps. Together with the bulk and the anchor they give $6n+2$ disjoint uniform intervals. The four target intervals do not change with the perturbations.

\shead{Nonadaptive analytic observations}
If the $K$ observations are fixed in advance, even arbitrary real analytic scalar observations on this parameter box require $K\ge n-1$ to recover the value. To prove this, let $r$ be the maximal Jacobian rank of the observation map. At points of rank $r$, the constant rank theorem makes the observation fibers smooth. Any differentiable quantity recovered by an arbitrary decoder must have differential in the row space there, since it is constant on the local fiber.

Each $i$ wins on a nonempty open set, which meets the rank-$r$ locus by analyticity. Augmenting the Jacobian by the row $\dd(C-4\Delta_i)$ gives vanishing $(r+1)$-minors on this open intersection. They vanish everywhere by analyticity. At a common rank-$r$ point the row space therefore contains all differences $\dd(\Delta_i-\Delta_n)$, $i<n$. They are independent, since the intervals may be chosen with $\Delta_i'>0$. This gives $K\ge r\ge n-1$.

Adaptivity can change the whole polynomial after any observation. The next lemma is used to keep many independently variable candidates even after freezing an arbitrary history.

\subsection{A bound for one more polynomial observation}
\begin{lem}\label{elim}
Let $Z$ consist of any number of independent blocks $Z_i=(x_i,\beta_i(x_i))$ with $\beta_i$ real analytic near zero. Suppose $Y$ has $m$ coordinates specified locally by $m$ polynomial equations $E_j(Y,Z)=0$ with invertible $Y$-Jacobian at the basepoint. All equations and an observation $P(Y,Z)$ have total degree at most $D\ge2$. If the observation on this analytic graph is nonconstant as a germ, then it is nonconstant with all but at most
\[
 b(m,D)=D(D+1)^m
\]
free blocks held at zero parameter.
\end{lem}
\begin{proof}
Subtract the base value from $P$. When $m=0$, expanding the polynomial shows that each nonzero Taylor monomial uses at most $D$ blocks. For $m>0$ introduce an auxiliary variable $\tau$ and replace the equations by
\[
 E_j(Y,Z)+\tau Y_j^{D+1}=0 .
\]
The implicit function theorem gives a local analytic solution $Y(x,\tau)$ on the chosen free blocks, with the old solution at $\tau=0$.

For $\tau\ne0$ use the $(D+1)^m$ monomials $Y^\gamma$ with $0\le\gamma_j\le D$. Reduce $P Y^\gamma$ by replacing $Y_j^{D+1}$ with $-E_j/\tau$ whenever possible. Each replacement lowers the total degree in $(Y,Z)$ by at least one for every resulting term. The reduction terminates and gives, at every perturbed solution,
\[
 P Y^\gamma=\sum_{\rho} M_{\gamma\rho}(Z,\tau)Y^\rho,
 \qquad \deg_Z M_{\gamma\rho}\le D+|\gamma|-|\rho|,
\]
where the entries are Laurent polynomials in $\tau$ and polynomials in $Z$. The bound follows by subtracting the remaining $Y$-degree $|\rho|$ from the original degree bound $D+|\gamma|$.

The vector of monomial values contains the entry one. It is a nonzero eigenvector of $M$ with eigenvalue $P$, regardless of linear relations among these monomials at the solution. Thus $\det(TI-M)$ vanishes at $T=P$. Each nonzero determinant product, indexed by a permutation $\sigma$ of the monomials, has $Z$-degree at most
\[
 \sum_\gamma\big(D+|\gamma|-|\sigma(\gamma)|\big)=D(D+1)^m .
\]
The diagonal variable $T$ has $Z$-degree zero, so it satisfies the same bound.

Substitute $Z=Z(x)$ and take the lowest power of $\tau$ whose coefficient is not identically zero as a polynomial in $T$ with analytic germ coefficients. Such a power exists by monicity. Dividing by that power and letting $\tau\to0$ gives a nonzero polynomial relation for $P$ on the original graph. Cancel any common factor $T^j$ in it. This is valid since the evaluated $P$ is a nonzero germ and the ring of analytic germs is a domain.

The relation holds on a neighborhood after cancellation. Its constant coefficient gives a nonzero germ $H(Z(x))$ that vanishes wherever $P=0$. Its ambient degree is at most $b(m,D)$. Each Taylor monomial involves at most that many free blocks, since each ambient coordinate depends on one block only. Keep the support of one nonzero monomial and freeze the other parameters at zero. Then $H$ is not identically zero there, so $P$ is nonconstant there.
\end{proof}

\subsection{An adversary for arbitrary adaptive choices}
\begin{proof}[Proof of Theorem~\ref{momentlower}]
Take $a=\max\{2,d\}$ and $b_*=b(2K,a)=a(a+1)^{2K}$. By \eqref{eq:n}, $n>Kb_*+1$. An early stop can be padded with constant observations. We construct a common history of answers for which the following properties hold after every observation.
\begin{itemize}\setlength{\itemsep}{2pt}
 \item Each remaining free block has an independent parameter near zero. Every discarded block has a strictly negative parameter at the current basepoint, and stays negative on a smaller neighborhood.
 \item Some discarded blocks are fixed constants. The others are determined analytically by the free parameters. If there are $j$ of the latter blocks, their $2j$ ambient coordinates $Y$ satisfy $j$ of the equations \eqref{conic} and $j$ frozen observation equations with invertible $Y$-Jacobian.
 \item Every observation so far is constant on this graph and at most $b_*$ blocks have been discarded per observation.
\end{itemize}
Initially all blocks are free. At a fixed history the next response is a polynomial of degree at most $a$. If it is constant on the analytic graph near the basepoint, keep that value and shrink the neighborhood. Otherwise Lemma~\ref{elim} gives a subset of at most $b_*$ free blocks on which it varies when all other free parameters are zero.

In this subset we can choose all parameters strictly negative and arbitrarily small, with a nonzero partial derivative of the restricted observation in one of them. Indeed if all partial derivatives vanished on the negative open box, analyticity would force constancy. Freeze the response at this new point. Discard the selected subset, fixing all its parameters except the one with nonzero partial derivative. Add that block's two coordinates to $Y$, with its equation \eqref{conic} and the new response equation.

The enlarged Jacobian is invertible. First solve its conic for $\beta_i$ and the old equations for the old $Y$. The derivative of the remaining scalar equation in $\theta_i$ is precisely the nonzero partial derivative just selected. The implicit function theorem proves the invariant. Earlier dependent parameters remain negative by choosing the new point sufficiently close and shrinking neighborhoods. Constant observations that were skipped earlier remain constant on the smaller graph.

After $K$ steps at least two independent blocks are still free. When all free parameters are zero, every discarded candidate loses, because its parameter is strictly negative. Varying a single free parameter through zero, keeping the others at zero, gives a corner in \eqref{max} with a nonzero derivative jump. The analytic term cannot remove it. Thus $D^2$ is not constant on this single transcript. Choosing either of two free parameters positive in turn also forces two distinct unique winners with different values of \eqref{H}. This proves both impossibilities, including any decoder for $D$ by squaring.
\end{proof}

\section{Scope of the formula results}\label{sec:limits}
\shead{Symmetric laws}
If both centered laws are symmetric, let $U,V$ be the quantiles of their absolute values. Couple these magnitudes at a common uniform rank and multiply both by the same independent fair sign. This maximizes $\E X^2Y^2$ and $|\E XY|$ simultaneously by the rearrangement inequality. Consequently
\[
 D^2=K_0-4\int_0^1 U^2 V^2\dd u
              -8\left(\int_0^1 UV\dd u\right)^2 .
\]
The identity remains valid with atoms. For arbitrary marginals the counterexamples above exclude universal formulas of the two specified types.

\shead{Allowing a moving comparison inside an integral}
For the families in Section~\ref{sec:real} one can bypass the analytic obstruction by enlarging the allowed operations. For $t\in\mathcal I$ the exact expressions are
\[
 s(t)=\int_0^1\ind_{\{g(u)>z(t)\}}\dd u,\qquad
 V(t)=V_0(t)-32p\int_0^1 (g(u)-z(t))_+\dd u .
\]
They follow from strict decrease. The comparison depends jointly on the parameter and the integration variable. The operation goes beyond classical primitives and beyond the bounded-degree moment model. This example explains why an unrestricted statement about all expressions involving integral signs would be misleading.
\shead{Fixed finite support sizes}
When the two support sizes are fixed, a piecewise rational description of the squared distance follows directly from \eqref{red}. A convex function on a polytope attains its maximum at a vertex. Enumerate the forests in the bipartite graph, compute candidate flows by removing leaves, check all margins and signs, and compare the feasible scores. The count of forests can be large. Theorem~\ref{thm:main} gives a uniform polynomial bound as both support sizes grow by enumerating only the relevant projected vertices.

Theorem~\ref{thm:class} allows arbitrary finite algebraic solves but limits the other operations on the parameter. Theorem~\ref{momentlower} permits arbitrary functions of the observed numbers but bounds the number and degree of quantile observations. Neither result precludes an algorithm that uses more observations for more complicated inputs.

\appendix
\section{A weighted cycle with an exceptional cell}\label{sec:ex}
This example illustrates why a run must be expanded before its turns are read. Both lists below are centered with the indicated probabilities,
\[
\begin{array}{rlrl}
 x&=(-10,-4,-2,-1,5,6,9),&32r&=(1,7,8,6,3,6,1),\\
 y&=(-7,-5,-3,0,6,10,11),&32s&=(10,1,8,1,6,3,3).
\end{array}
\]
At $\lambda=4273/193$ the following table is optimal for \eqref{eq:linear}. The teal entries are regular path cells, orange marks the exception, and the boxed entry closes the cycle. Dots denote zeros.
\[
\renewcommand{\arraystretch}{1.23}\setlength{\arraycolsep}{7pt}
 64P=
 \begin{pmatrix}
 \bfu{1}&\cdot&\cdot&\cdot&\cdot&\cdot&\boxed{1}\\
 14&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 \bfu{5}&2&\bfu{9}&\cdot&\cdot&\cdot&\cdot\\
 \cdot&\cdot&\bfu{7}&2&\textcolor{ochre}{\mathbf3}&\cdot&\cdot\\
 \cdot&\cdot&\cdot&\cdot&6&\cdot&\cdot\\
 \cdot&\cdot&\cdot&\cdot&\bfu{3}&6&\bfu{3}\\
 \cdot&\cdot&\cdot&\cdot&\cdot&\cdot&2
 \end{pmatrix}.
\]
Optimality can be checked directly. For the costs $193x_i^2y_j^2+4273x_iy_j$, the two potential vectors are
\[
 \begin{aligned}
 u&=(0,-973854,-1147160,-1165190,-844610,-742544,449350),\\
 v&=(1244810,1209190,1179746,1165190,1146500,1693724,1865270).
 \end{aligned}
\]
Their sums $u_i+v_j$ majorize the costs with equality in all positive cells. The path in one-based indices is
\[
 (1,1),(3,1),(3,3),(4,3),\textcolor{ochre}{(4,5)},(6,5),(6,7).
\]
The signed differences between alternate sets of cycle cells are $B(Z)=193$ and $A(Z)=-4273$. Thus the parameter is forced. At $(4,5)$ we have $\lambda+4(-1)(6)=-359/193<0$.

\shead{The first regular run}
The cells inserted between its successive corners are $(2,1)$ and $(3,2)$. The expanded path, in units of $1/64$, has masses $1,14,5,2,9,7$. Its row cuts occur at $1,15,31$ and its column cuts at $20,22$. Merging gives the steps down, down, right, right, down. Retaining the endpoints and turns recovers exactly the first four cells of the recorded path. The second regular run inserts $(6,6)$.

Applying Algorithm 1 gives eleven vertices of the upper chain. The nonlinear maximum is attained by the table
\[
 32P_*=\begin{pmatrix}
 1&0&0&0&0&0&0\\
 7&0&0&0&0&0&0\\
 2&1&5&0&0&0&0\\
 0&0&3&1&2&0&0\\
 0&0&0&0&3&0&0\\
 0&0&0&0&1&3&2\\
 0&0&0&0&0&0&1
 \end{pmatrix}.
\]
Its row and column sums are $32r$ and $32s$ after scaling. Substitution in \eqref{red} gives $D^2=132769/16$.

\end{document}